\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\hypersetup{pdfauthor={Andres Aguilera}}
\title{Frankl's conjecture when every element\\ lies in at most three generators}
\newcommand{\HH}{\mathcal H}
\newcommand{\pp}{\mathbb P}
\begin{document}
\maketitle
\begin{abstract}
Let a finite nonempty list of nonempty finite sets be given. If each element belongs to at most three sets in the list, then some element occurs in at least half of their distinct unions, including the empty union. Generator sizes and pairwise intersections are unrestricted, and generators may contain one another. We work in the transposed incidence system. Local probability distributions on incident edges account for failed deletions, with additional transfers between states for nested generators. The proof is self-contained and uses no computation. The general union-closed sets conjecture remains open.
\end{abstract}

\section{The point-degree bound}

Let $B_u$, $u\in V$, be a finite nonempty list of nonempty finite sets, let
$X=\bigcup_{u\in V} B_u$ and put
\[
  \F=\left\{\bigcup_{u\in I} B_u:I\subseteq V\right\},\qquad
  e_a=\{u:a\in B_u\}\quad(a\in X).
\]
In particular $\varnothing\in\F$. We count each union once, independently of its number of representations.

\begin{theorem}\label{main}
If $|e_a|\le3$ for all $a\in X$, there is an $a\in X$ with
$|\{F\in\F:a\in F\}|\ge|\F|/2$.
\end{theorem}

The conclusion persists on dropping the empty union. Frankl's conjecture, which asks for this conclusion for every finite union-closed family with nonempty union, remains open in general.

Knill~\cite{K} treated point degree at most two. The bipartite graph formulation of Bruhn, Charbit, Schaudt and Telle~\cite{B} gives, in particular, the subcubic case, where both sides have degree at most three. In Theorem~\ref{main} the generator side can have arbitrarily large degrees. Ganz~\cite[Theorems 1.1, 1.3 and 6.1]{G} proves the degree-four result for linear systems and gives sufficient overlap conditions in degree three. We remove the overlap restriction in degree three. In particular four-cycles in the incidence graph are allowed. We do not obtain the unrestricted degree-four statement.

Our proof shares the use of transposed incidences and deletion counts with~\cite{G}. We choose a distribution separately at each vertex. For incomparable generators the resulting bounds suffice directly. For strict containments the main issue is how to use the same distributions to allocate the unused portions of failed additions.

\section{States and deletion counts}

Discard duplicate generators and identify points having the same incidence set $e_a$. Each union either contains a whole class or misses it, so this preserves frequencies and the number of unions. If a reduced generator is a singleton, adjoining it injects the unions missing its point into those containing it. For a two-point generator, fix the trace outside it. Each nonempty fiber of possible traces on the pair contains $11$, which offsets $00$ in the sum of the two membership indicators minus one. Thus one of the points has frequency at least one half. Henceforth every vertex belongs to at least three distinct edges of $\HH=\{e_a:a\in X\}$.

Let $\D$ be the set of all unions of edges of $\HH$, called states. The bijection
\[
 F\longmapsto Y=\{u:B_u\not\subseteq F\},\qquad
 Y\longmapsto \bigcup_{u\notin Y} B_u
\]
follows because $Y$ is the union of the edges of the missing points. Conversely each vertex of a state belongs to an edge contained in it, whose point is missed by the indicated inverse. Thus $a\notin F$ precisely when $e_a\subseteq Y$. Suppose the theorem fails. For uniform $Y\in\D$ we then have
\begin{equation}\label{fail}
 \pp(e\subseteq Y)>1/2\qquad(e\in\HH).
\end{equation}

Choose probabilities $\alpha_{u,e}$ on the edges through each $u$. An edge is active in $Y$ if contained in $Y$. For $u\in Y$ set
\[
 A_u=\sum_{u\in e\subseteq Y}\alpha_{u,e},\quad d_u=2(1-A_u),\quad
 S_u=\bigcap_{u\in e\subseteq Y}(e\setminus\{u\}),\quad s_u=|S_u|.
\]
All edge indices range over $\HH$. Write $u\to v$ if $v\in S_u$, and let $m_v$ count arrows into $v$. Let $b(Y)$ count $u\notin Y$ with $Y+u\notin\D$, where $+$ and $-$ denote insertion and deletion. Deleting $v\in Y$ fails exactly when another vertex loses all its active edges, that is, when $m_v>0$. Pairing states differing only at $v$ gives
\[
 \sum_v(2\pp(v\in Y)-1)=
 \E\left[\sum_{v\in Y}\one_{\{m_v>0\}}-b(Y)\right].
\]
On the other hand, by~\eqref{fail},
\[
 \E[\one_{\{u\in Y\}}d_u]
 =2\pp(u\in Y)-2\sum_{e\ni u}\alpha_{u,e}\pp(e\subseteq Y)
 <2\pp(u\in Y)-1 ,
\]
where the integrand is zero for absent $u$. Since $\sum s_u=\sum m_v$ in each state, it suffices to prove
\begin{equation}\label{account}
 \sum_{Y\in\D}\sum_{u\in Y}(s_u-d_u)
 \ \le\ \sum_{Y\in\D}\left[b(Y)+\sum_{v\in Y}(m_v-1)_+\right].
\end{equation}
Indeed, summing the strict inequalities would give the reverse strict inequality.

Give each arrow out of $u$ the charge
$r_u=(s_u-d_u)_+/s_u$ for $s_u>0$, and put $r_u=0$ otherwise.
This is $(2A_u-1)_+$ when $s_u=1$ and $A_u$ when $s_u=2$. In particular $r_u\le A_u$. We may also use $(d_u-s_u)_+$ at $(Y,u)$ on the right of~\eqref{account} if we count only positive parts on the left.

\section{Choosing the distributions}

Call $u$ a child of $v$ if $B_u\subsetneq B_v$. Every edge through $u$ contains $v$. Two parents would force all these edges to be the same triple. Thus the parent is unique, and a parent cannot itself be a child. Use uniform weights at each child. A present child always points to its parent. If $s_u=2$, there is a unique active triple through $u$, giving $r_u\le1/3$. Call a child high in $Y$ if $r_u>1/2$. Then $s_u=1$, $A_u>3/4$, and at least three edges through $u$ are active. Deleting any one vertex other than $u$ and its parent destroys at most one of them.

At each parent $v$ choose two witness edges meeting only at $v$, each with weight $1/2$. With one child $h$, first pick an edge through $v$ avoiding $h$ by strict inclusion. Among the at least three edges through $h$, at most two meet this first edge outside $v$. Choose one of the others. With several children, mark two, $h,t$. Choose an edge through $h$ avoiding $t$, then one through $t$ avoiding the first edge outside $v$, by the same count. With just one child mark it. Each marked child has its own fixed witness. These choices do not depend on the state.

At a vertex $u$ which is neither parent nor child, the intersection of its incident edges is $\{u\}$. Give full weight to a singleton if available, or equal weights to two edges meeting just at $u$ if possible. Otherwise the sets $e-\{u\}$ intersect pairwise with empty total intersection. They must be pairs, and include $ab,ac,bc$ for distinct $a,b,c$. Indeed two of the pairs meet at $a$, and a pair avoiding $a$ must meet both $ab$ and $ac$. Give the corresponding three edges weight $1/3$ each.

Consequently $r_u\le1/2$ at every nonchild. Indeed, for $s_u=1$ the mass on edges through the required partner is at most $2/3$, and for $s_u=2$ the unique active triple has weight at most $1/2$. At a parent with $s_u=1$ we even have $r_u=0$.

\section{Paying the arrows}

Each failed addition $(Z,x)$ counted by $b(Z)$ supplies one unit, divided into portions $\alpha_{x,e}$. If $m_v=1$ and $x\to v$, put $Z=Y-\{v,x\}$. All remaining vertices have support avoiding $v$, hence also avoiding $x$. Thus $Z\in\D$, while $Z+x\notin\D$. Pay $r_x$ from the portions for the active edges through $x$, of total mass $A_x$. Each such edge satisfies $e\setminus Z=\{x,v\}$, so for fixed $(Z,x,e)$ we recover $v$ and $Y$. Only the charge itself is spent.

For $m_v\ge2$ first use $m_v-1$ at $v$. The remaining deficit is
\[
 \eta_v=\left[1-\sum_{x\to v}(1-r_x)\right]_+ .
\]
If positive, all but at most one of the incoming vertices are high children of $v$. Indeed a high child has only its parent as target. If $\eta_v>1/2$ all incoming vertices are high. Always $\eta_v\le1$.

Fix a positive deficit and a high child $h\to v$. If $x\ne v$ points to $h$, it points also to $v$ and has just one active edge, $\{x,h,v\}$. Thus $x$ is not high. Also $S_v\subseteq\{h\}$ since the active edges through $h$ intersect in $\{h,v\}$.

If $m_v=2$ and the other source $x$ points also to $h$, put $Z=Y-\{v,h,x\}$. The remaining vertices have support avoiding $v$, hence avoiding $x,h$. Adding $x$ alone fails. Charge $\eta_v\le r_x=\alpha_{x,e}$ to the portion for $e=\{x,h,v\}$ of $(Z,x)$. Here all three vertices of $e$ are missing, so this is separate from the preceding two-vertex payments. We recover $Y=Z\cup e$ and distinguish the parent from its child in $e-x$ by inclusion. This settles every deficit with $s_v>0$: then $v\to h$, so all sources other than $h$ point also to $h$ and there is exactly one such source.

\section{The reserves at a parent}

Every outstanding deficit has $s_v=0$. If $d_v=2$, pay it locally and reserve at least one unit. If $d_v=1$, spend up to $1/2$ on it and reserve the other half. Make these reservations also when no payment is needed.

In the latter case an unpaid remainder requires $\eta_v>1/2$. All sources are high, so both witnesses belong to marked children. Only one witness is active, say that of $t$. Delete $t$. The state $W=Y-t$ is legal: $v$ does not point to $t$, and any other vertex pointing to $t$ would be a nonhigh source into $v$. Now $d_v(W)=2$. A different high child retains at least two active edges, giving $s_v(W)\le1$. If it is one, $d_v(W)-s_v(W)=1$ is unused. If zero, the preceding reservation supplies one unit. At most two states can send a remainder here, by adding back one of the two marked children. Each sends at most $1/2$.

\section{Both witnesses active}

It remains to pay a positive deficit at $v$ with $s_v=d_v=0$. We can send it by deleting marked high children, at most $1/2$ per deletion. With only one child it is high, and the sole other source cannot point to it, by the three-vertex payment in Section~4. With two marked children both are present. If just one is high, the other cannot point to it because its own active witness avoids it. No third source can point to it either, as this would give a second nonhigh source. If both are high, the at most one nonhigh source can point to at most one of them, since its active edge would otherwise contain itself, both children and $v$. Thus one deletion is possible, and when $\eta_v>1/2$ both are possible. Send the entire deficit by one such deletion when $\eta_v\le1/2$, and split it equally otherwise.

For a chosen child $h$ let $Q=Y-h$. The witness $e$ of $h$ is lost and the other witness $f$ remains active. Thus $d_v(Q)=1$. For fixed $Q,v$ the missing witness identifies $h$, so there is at most one transfer. The sources into $v$ in $Q$ are exactly the previous ones except $h$: all lost edges used $v$, so no support avoiding $v$ was lost. At least one source remains.

If $s_v(Q)=0$, use the reserved half. Suppose $S_v(Q)=\{z\}$. The arrow from $v$ has zero charge. For $m_z(Q)=1$ use the unused portion $f$ of the ordinary failed addition $(Q-\{v,z\},v)$, with the same uniqueness as in Section~4.

For $m_z(Q)\ge2$, some $x\ne z$ points to $v$ in $Q$. Indeed, if the only source into $v$ were $z$, then $z\to v$ and any source into $z$ besides $v$ would also point to $v$, a contradiction. Now $x$ points to $z$ as well, so its unique active edge is $\{x,v,z\}$. At $z$ the contributions $1-r_v=1$ and $1-r_x\ge1/2$ leave slack. For fixed $Q,z$ the pairs $(v,x)$ used this way are disjoint: each $v$ occurs once and has one target, while each $x$ has two targets identifying the corresponding $v$ besides $z$. For $\ell\ge1$ transfers the unused amount at $z$ is at least $3\ell/2-1\ge\ell/2$. No other step draws on this slack.

\newpage
\section{A single remaining triple}

Finally let $s_v(Q)=2$. The sole active edge through $v$ in $Q$ is the triple $f$. Every source into $v$ there has only this support. None was high in $Y$, since a different high child would retain at least two active edges. Thus there is exactly one such source $x$. We have $v\to x$ and $m_x(Q)=1$, since any further source into $x$ would point to $v$ too.

Set $Z=Q-\{v,x\}$. The ordinary payment for $v\to x$ can use the half of $(Z,v)$ indexed by $f$. Use the other half, indexed by $e$, for our transfer. Since $e\cap f=\{v\}$, we have $e\setminus Z=\{v,h\}$. The only possible ordinary use of this half is in $Z\cup\{v,h\}=Y-x$. This is a state: $Z$ supports itself and $h$ retains at least two active edges through $v$. Thus $s_v\le1$ there and the charge from $v$ vanishes, since only $e$ is active among the witnesses.

Nor can the one-target case of Section~6 use this half. Its remaining witness would have to be $e$ in $Y-x$. The child deleted from the other witness $f$ would have to be $x$, the only missing vertex of $f$. This reconstructs $Y$, in which $x$ was not high. Finally $(Z,v,e)$ identifies the deleted child $h$ and the opposite witness $f$, with $f\setminus Z=\{v,x\}$. Hence this last payment is unique. All the charges fit in~\eqref{account}, proving Theorem~\ref{main}.\hfill$\square$
\paragraph{Acknowledgment and license.}
OpenAI Codex assisted with the mathematical arguments, checks and writing.
The text was generated primarily with AI. The author takes responsibility
for the paper. This work is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}